\documentclass[11pt]{amsart}
\usepackage{amsmath,amssymb,booktabs,hyperref}
\hypersetup{hidelinks}
\newtheorem{theorem}{Theorem}
\title[A singular Kendall coset matrix]{A singular Kendall coset matrix for the partition $(2,2,2)$}
\author{Pragyaan Gaur}
\address{Department of Physics, National Institute of Technology Agartala, India}
\date{30 December 2026}
\begin{document}
\emergencystretch=3em
\begin{abstract}
For the action of $S_6$ on the right cosets of the Young subgroup of type
$(2,2,2)$, the sum of the identity and the five adjacent transposition
matrices is singular. We give an integral kernel vector as a signed sum
of eight matching indicators. This disproves the matrix assertion of
Conjecture 3.8 of Abdollahi et al. at the smallest permitted prime, $p=3$.
The nonexistence of a perfect single-error-correcting Kendall code in
$S_6$ remains valid.
\end{abstract}
\maketitle
\section{The matrix}
The Kendall distance between permutations counts the minimum number
of swaps of consecutive positions needed to transform one into the other.
A $1$-perfect code partitions the symmetric group into balls of radius one.
Abdollahi et al.\ \cite[Proposition 3.6 and Conjecture 3.8]{A} propose an
invertibility test to exclude such codes in length $2p$, for primes $p\ge3$.
The note following the conjecture reports a successful software check
at $p=3,5,7$. We use the right action specified in their Lemma 2.13.

Let $n=2p$ and let $H$ preserve each of three consecutive blocks of
sizes $p-1,p-1,2$ setwise. Put $X=H\backslash S_n$ and let
$\rho(s)_{x,y}=\mathbf1_{xs=y}$ for $x,y\in X$. With $s_i=(i\ i+1)$, put
\[
 M=I+\sum_{i=1}^{n-1}\rho(s_i).
\]
If a swap fixes a coset, its contribution adds to the diagonal entry.
In particular, suppressing loops would change the matrix.

\begin{theorem}
For $p=3$ the integer matrix $M$ has determinant zero.
\end{theorem}

\begin{proof}
Label the three pairs $\{1,2\},\{3,4\},\{5,6\}$ by $0,1,2$, respectively,
and write $b(j)$ for the label of $j$. Assign to $Hg$ the word
$(b(g(1)),\ldots,b(g(6)))$. Two permutations $g,h$ give the same
word precisely when $hg^{-1}$ preserves each pair. Each word with two
copies of each label occurs, by assigning the two values of each pair
to the two positions bearing its label. Thus there are $6!/2^3=90$
cosets. Right multiplication by $s_i$ exchanges letters $i$ and $i+1$.

For a word $w$, write $[ij]=\mathbf1_{w_i=w_j}$. Abbreviate
$[ij][kl][mn]$ by $D_{ijklmn}$. Consider the following function of $w$:
\begin{align*}
 v={}&D_{123645}+D_{132456}+D_{152346}+D_{142635}\\
    &-D_{123546}-D_{132645}-D_{142356}-D_{152436}.
\end{align*}
At $001212$ only $D_{123546}$ contributes, so $v(001212)=-1$.

For each of the two rows of four terms, take the unsigned sum and
apply $M$. Each matching contributes itself and the five matchings
obtained by interchanging consecutive indices. Order each pair and
then order the pairs by their first entries. For example,
\[
 MD_{123645}=3D_{123645}+D_{132645}+2D_{123546}.
\]
Indeed, swaps $s_1,s_4$ preserve the matching, $s_2$ gives the middle
term, and $s_3,s_5$ give the last. The table lists the coefficients
obtained from \emph{each} row, with all omitted coefficients zero.
\begin{center}
\begin{tabular}{cl}
\toprule
Coefficient & Subscripts of matching indicators \\
\midrule
1 & $123456,142635,152436,152634,162345,162435$\\
2 & $123546,132456,132546,132645,142536,152346$\\
3 & $123645,142356$\\
\bottomrule
\end{tabular}
\end{center}
The two expansions agree term by term, so $Mv=0$.
\end{proof}

\section{Scope and verification}
Buzaglo and Etzion \cite{B} already excluded a $1$-perfect code in $S_6$.
The example invalidates the proposed invertibility argument at this
length. It supplies no perfect code and makes no assertion about the
matrices for larger primes.

The accompanying Lean file \texttt{KendallSix.lean} defines the subgroup,
right cosets and integer matrix. It proves the kernel identity by ring
normalization, proves nonvanishing at the coset of $(3\ 4)$ and proves that the determinant vanishes. A separate exact computation in
\texttt{verify.py} gives rank $89$ over $\mathbb Q$. The rank calculation
is outside Lean and is unnecessary for the theorem.

\paragraph{Acknowledgments and disclosure.}
The calculation arose while extending the Formal Conjectures entry for
\cite{A}. OpenAI Codex performed the search, drafted the manuscript and
developed the verification code and Lean proof under the author's
direction. Independent review is pending.


\begin{thebibliography}{9}
\bibitem{A} A. Abdollahi, J. Bagherian, F. Jafari, M. Khatami,
F. Parvaresh and R. Sobhani, New upper bounds on the size of permutation
codes under Kendall $\tau$-metric, \emph{Cryptogr. Commun.} \textbf{15}
(2023), 891--903. Statement and numbering from
\href{https://arxiv.org/pdf/2303.02349v1}{arXiv:2303.02349v1}, p.~9.
\bibitem{B} S. Buzaglo and T. Etzion, Bounds on the size of permutation
codes with the Kendall $\tau$-metric, \emph{IEEE Trans. Inform. Theory}
\textbf{61} (2015), 3241--3250.
\end{thebibliography}
\end{document}